\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[colorlinks=true,urlcolor=blue!60!black,citecolor=blue!60!black,
  pdftitle={The two-distinct-values variant of Flatten},pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{The two-distinct-values variant of Flatten}
\author{Daniel Cahill\thanks{Research portfolio:
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{\texttt{daniel-cahill.drakokorian.chatgpt.site}};
ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Hida's third proposed variant of the game of Flatten restricts play to
partitions with at most two distinct part values. We classify every
normal-play P-position in this restricted game. A nonconstant partition
is losing precisely when the index of the first failed modular-rectangle
test on a descending remainder chain is odd. The classification requires
no search over game outcomes. The complete result, including the
indexed move correspondence and an executable arithmetic test, is
verified in Lean 4.
\end{abstract}

\section{The restricted game and the answer}

In Hida's game of Flatten~\cite{hida}, a position is a nonempty
weakly decreasing list of positive integers, or equivalently a partition
of a positive integer $n$. An allowed move from
$l=(l_1,\ldots,l_k)$ to $m=(m_1,\ldots,m_{k'})$ has the following
conditions (Definition 1 of~\cite{hida}):
\begin{enumerate}
\item $m$ is a partition of the same $n$, with $k'>k$;
\item $m_j\le l_j$ for $1\le j\le k$;
\item $m_j=l_k$ for $k\le j<k'$;
\item if $m_{k'}<l_k$, then $m_j=l_k$ for every $j<k'$.
\end{enumerate}
A two-player normal-play position is a P-position if no move from it
leads to a P-position. This definition terminates because each move
strictly increases the number of positive parts at fixed total.

Here we consider exactly the third variant in Section 4 of~\cite{hida}:
the position must have at most two distinct part values, and the legal
moves are those original moves whose targets also have at most two
distinct values. Multiplicities are otherwise arbitrary. Earlier work
on counts and limits for the unrestricted game~\cite{earlier} explicitly
does not cover this variant.

Write $b^v$ for $v$ consecutive parts of value $b$. Every nonconstant
position has the unique form $((b+d)^u,b^v)$, with $b,d,u,v>0$ and
\[
 n=(u+v)b+ud.
\]
Define $M_n(b,u,d)$ to hold if $b\nmid n$ and the rectangle
$1\le i\le u$, $1\le j\le d$ contains no point other than $(u,d)$
satisfying $ij\equiv n\pmod b$.

\begin{theorem}
Every constant partition is a P-position. For any nonconstant
position, start the chain at $(b_0,u_0,d_0)=(b,u,d)$ and, as long as
$b_i\nmid n$, put
\[
 b_{i+1}=n\bmod b_i,\qquad
 u_{i+1}=\lfloor n/b_i\rfloor,\qquad
 d_{i+1}=b_i-b_{i+1}.
\]
Let $J$ be the first index at which $M_n(b_i,u_i,d_i)$ fails,
including the terminal index $b_i\mid n$ if necessary. Then
the original position is a P-position if and only if $J$ is odd.
\end{theorem}

The chain terminates since the new minimum is positive and strictly
smaller whenever a remainder is nonzero. The criterion requires only
finite modular-rectangle tests and integer division, independent of
the original game's outcome graph.

\section{All moves at a fixed minimum}

Constant partitions are terminal: the first $k$ new entries cannot
exceed the old constant $b$, and the $k$th entry must be $b$.
Sortedness therefore forces the first $k$ entries to be $b$, already
using the whole sum. The required additional positive part is impossible.

For a nonconstant position with minimum $b$, let $n=qb+r$, $0\le r<b$,
and define its full-flattening successor
\[
 F_n(b)=\begin{cases}(b^q),&r=0,\\(b^q,r),&r>0.\end{cases}
\]
Since $n=(u+v)b+ud$ with $ud>0$, this successor has strictly more
parts than the original. It is always legal, and is a valid position
in the restricted game.

\begin{lemma}
The legal successors from $((b+d)^u,b^v)$ are precisely $F_n(b)$
and the partitions $((b+j)^i,b^{v'})$ specified by
\[
 1\le i\le u,\quad 1\le j\le d,\quad (i,j)\ne(u,d),
 \quad ij\equiv n\pmod b,\quad
 v'=\frac{n-ij}{b}-i.
\]
Every listed $v'$ is a positive integer.
\end{lemma}
\begin{proof}
The minimum of a successor is at most $b$ by the third indexed
condition and sortedness. If it is strictly below $b$, the fourth
condition forces all other entries to be $b$, and division of $n$
by $b$ gives exactly $F_n(b)$. If the successor is constant with
minimum $b$, the same conclusion holds, with remainder zero.

It remains to consider a nonconstant successor of minimum $b$,
necessarily $((b+j)^i,b^{v'})$. Its first $u+1$ entries obey the old
indexed bounds, giving $i\le u$; the first entry bound gives $j\le d$.
The sum condition is
\[
 n=(i+v')b+ij.
\]
In particular $ij\equiv n\pmod b$. Since the length has increased,
$ij<ud$, hence $(i,j)\ne(u,d)$.

Conversely, every pair in the displayed rectangle satisfying
the stated modular condition has $ij<ud$, since both coordinates
are positive and one has strictly decreased. Therefore
$(n-ij)/b>u+v$, and
$v'=(n-ij)/b-i>0$. The new partition has the same total, is strictly
longer, and meets the first indexed bounds because $i\le u,j\le d$.
Its entries from the old final index onward are all $b$, and its
minimum has not decreased. Thus every such pair is a legal option.
\end{proof}

\section{Outcome within a minimum fibre}

Fix $n$ and a minimum $b$ for which a nonconstant position exists.
The feasible nonconstant positions are encoded by positive
coordinate pairs $(u,d)$, with $ud\equiv n\pmod b$ and
$(n-ud)/b\ge u+1$. The preceding lemma shows that every proper
coordinatewise smaller congruent pair is also feasible and
directly accessible, not merely accessible by a chain of moves.

Call a pair minimal if its rectangle contains no distinct congruent
pair. Every nonminimal pair directly reaches a minimal pair:
choose a proper congruent predecessor of least product. Any
proper predecessor of that pair would also be a proper predecessor
of the original, with strictly smaller product, a contradiction.

\begin{lemma}
A nonconstant position $((b+d)^u,b^v)$ is a P-position if and only if
$M_n(b,u,d)$ holds and $F_n(b)$ is not a P-position.
\end{lemma}
\begin{proof}
When $b\mid n$, the full-flattening successor is constant, hence P,
and all current nonconstant positions are N. The asserted criterion
also fails.

Suppose $b\nmid n$. The full-flattening successor is the same for all
positions in this minimum fibre. If it is P, every current position
is N. If it is N, each minimal pair has exactly this one successor
and is therefore P. Every nonminimal pair directly reaches a
minimal pair, which is now known to be P, and is N. The claim follows.
\end{proof}

\begin{proof}[Proof of Theorem 1]
When $r=n\bmod b>0$, the full-flattening successor $(b^{\lfloor
n/b\rfloor},r)$ corresponds to the next triple in the stated remainder
chain, with the smaller value occurring once. Its minimum is $r<b$,
both multiplicities and the difference of the two values are positive,
and the sum remains $n$. Thus the chain stays within the valid
nonconstant positions until it reaches a minimum dividing $n$.

At the first failed test $M_n$ the position is N, by the previous
lemma, regardless of the status of later states.
At every preceding successful test the lemma gives P if and only if
the next state is N. Reading backwards over the $J$ steps therefore
gives P exactly when $J$ is odd. The terminal constant case was
proved separately.
\end{proof}

\section{Arithmetic implementation and verification}

For clarity, the complete arithmetic classifier for a nonconstant
position is the following pseudocode. The constant case returns P
immediately.
\begin{verbatim}
J = 0
while n mod b != 0:
    if there exist 1 <= i <= u, 1 <= j <= d, (i,j) != (u,d)
       with i*j mod b = n mod b:
        break
    r = n mod b
    (b,u,d) = (r, floor(n/b), b-r)
    J = J+1
return (J mod 2 == 1)
\end{verbatim}
Each tuple update is simultaneous. This finite explicit rectangle
test is the one implemented in the formal development, so no
modular inverse subroutine is needed.

The archive contains a full Lean 4 development, pinned dependencies,
an exact source-only replay script and a separate finite diagnostic.
The indexed move in the supplied earlier unrestricted-game source
\cite{earlier} is reused, with its unrelated outcome corollary
omitted; the two prior generic modules on partitions and moves
are unchanged. Seven new modules prove the restricted move
classification, direct minimal descent, local outcome rule, chain
parity and executable arithmetic criterion.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Formal result (namespace \texttt{Variant}) & Scope\\
\midrule
\texttt{move\_cases}, \texttt{below\_move} & All restricted moves\\
\texttt{P\_iff\_minimal} & Minimum-fibre outcome\\
\texttt{P\_iff\_failIndex} & Remainder parity\\
\texttt{rectTest\_correct} & Executable rectangle check\\
\texttt{failIndexExec\_correct} & Executable chain check\\
\texttt{full\_literal\_third\_variant} & All original positions\\
\texttt{literal\_outcome\_equation} & Literal normal-play rule\\
\bottomrule
\end{tabular}
\end{center}

The final theorem quantifies over every nonempty sorted list of
positive integers with at most two distinct entries. Its outcome is
defined recursively from exactly the original indexed move with
both endpoints restricted to this universe. The included clean
source-only replay of Lean 4.19.0 at trust level zero checks all
twelve source files, including the audit. The final theorem depends
only on propositional extensionality, classical choice and quotient
soundness. No game enumeration is assumed by the proof.
For an independent finite diagnostic, a Python script compares
the classification to direct literal normal play on every such
partition of every $n\le55$: 9,201 states, of which 946 are P,
with no discrepancies.

\paragraph{Disclosure.}
The named author directed the research. OpenAI AI systems assisted
with literature screening, discovery, proof development, formalization,
verification and manuscript preparation. The earlier unrestricted
result and Hida's original question and move definition are explicitly
credited. The scope is confined to the third proposed variant;
no claim about the other variants or exhaustive priority is made.

\end{document}